\documentclass[11pt]{article}
\usepackage[letterpaper,margin=0.85in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor,graphicx,booktabs}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\definecolor{ink}{HTML}{233B5C}
\definecolor{lake}{HTML}{007975}
\definecolor{ember}{HTML}{AB471D}
\definecolor{mist}{HTML}{DCE6F1}
\definecolor{pool}{HTML}{D4EDE8}
\definecolor{sand}{HTML}{F8E5D8}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Stabilizer rank in low-energy bands of non-Abelian quantum doubles},pdfauthor={Mark Gladden}}
\newtheorem{main}{Theorem}

\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{corollary}[proposition]{Corollary}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\vect}{\operatorname{vec}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\sproj}{\mathcal S}
\newcommand{\vtx}{\mathcal V}
\newcommand{\supp}{\operatorname{supp}}
\title{Stabilizer rank in low-energy bands\\of non-Abelian quantum doubles}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For a fixed finite non-Abelian group, consider the low-energy band of its untwisted quantum double after any local unitary circuit of bounded depth and range. Assume exponential approximate stabilizer rank for powers of the \(T\) state at Euclidean error \(1/2\). We prove that a vector of stabilizer rank \(r\) has at most a fraction \(r2^{-cn}\) of its squared norm in the rotated band. Here \(n\) counts edges, and the positive rate \(c\) and energy density depend on the circuit bounds. We allow local isometric encodings in qubits with a specified penalty for unused levels, on closed orientable surfaces with a positive density of separated square patches. Bell measurements on matching shells in a state and its complex conjugate extract pure factors from mixed disk marginals. Summing over all outcomes controls arbitrary complex superpositions. The estimate survives weak noncommuting perturbations of bounded energy bandwidth. At sufficiently low fixed temperature, the Gibbs state has trace distance tending to one from convex mixtures of shallow rotations of pure states with a common rank bound \(2^{o(n)}\).
\end{abstract}

\section{The low-energy question}\label{sec:intro}
A state can have exponentially small overlap with every stabilizer and still leave a difficult approximation problem. For a superposition of stabilizers the triangle inequality costs the sum of the absolute coefficients. This cost can depend on how close the spanning vectors are to linear dependence. In a quantum double there is a second choice of superposition. A low-energy vector can combine many excitation patterns, with no particular region free of excitations in all of them. We allow both choices simultaneously.

Our result bounds the largest squared overlap between the two subspaces, the rotated band and any span of \(r\) stabilizers, by \(r\) times an exponentially small quantity. To control the dependence on \(r\), we turn a mixed local obstruction into a family of pure states by measuring pairs of corresponding shells in two copies, one complex conjugated.

On qubits, write \(\chi(v)\) for the smallest number of pure stabilizer states whose complex linear span contains \(v\), and put \(\chi(0)=0\). For a unit vector \(x\), let
\[
 \chi_\delta(x)=\min_{\norm{v-x}\le\delta}\chi(v).
\]
The approximant \(v\) has arbitrary norm. We use Euclidean distance and natural logarithms. Our rank estimates assume
\begin{equation}\label{eq:T}
 \chi_{1/2}(\ket{T}^{\otimes j})\ge 2^{\gamma j}
 \quad\text{for some \(\gamma>0\) and all sufficiently large \(j\)},\qquad
 \ket T=\frac{\ket0+e^{i\pi/4}\ket1}{\sqrt2}.
 \tag{T}
\end{equation}
Labib and Russo \cite[Theorem~1, Corollary~2]{LR} give the stronger bound
\(\lvert\langle T^{\otimes j},v\rangle\rvert^2\le 2^{-0.003403j}\chi(v)\norm v^2\),
using OpenAI's planar estimates \cite[Theorems~5.8 and~8.1]{Arith}. Lu and Ding \cite[Theorem~1.1]{LD} and Liu and Zhou \cite[Theorem~1]{LZ} also give sufficient bounds under planar tensor hypotheses. We apply Gamboa Salazar's theorem \cite[Theorem~2]{GS} to pass from \eqref{eq:T} to products of different pure states.

\subsection{Model and result}
Let \(G\) be a fixed finite non-Abelian group. Take a finite cellulation of a connected closed orientable surface, with bounded vertex and face degrees and \(n\) oriented edges. In Kitaev's untwisted model \cite[\S4]{Kitaev}, an edge carries a copy of \(\C[G]\). The star \(A_v\) averages the action of \(h\in G\) at \(v\), multiplying outgoing labels on the left by \(h\) and incoming labels on the right by \(h^{-1}\). A face projector \(B_f\) tests whether the product around the face in traversal order is the identity, inverting labels on reversed edges. The stars are commuting projections because the actions at different vertices commute. They preserve trivial holonomy, so they commute with the diagonal face projections.

Fix \(k\) with \(2^k\ge |G|\). On each edge \(e\) take any isometry \(J_e:\C[G]\to(\C^2)^{\otimes k}\). For each satisfaction check \(C\), let \(S\) be the incident edges of its star or the boundary edges of its face. Use \(J_S C J_S^\dagger\) on \(S\), where \(J_S=\bigotimes_{e\in S}J_e\), tensored with the identity off \(S\). Continue to write \(A_v,B_f\) for the embedded checks. Put
\begin{equation}\label{eq:H}
 H=\sum_v(I-A_v)+\sum_f(I-B_f).
\end{equation}
On each joint sector specifying which edges lie in the valid subspaces and which in their orthogonal complements, a check touching any invalid edge vanishes. All surviving checks commute. Thus \(H\) counts failed checks and its zero space is entirely valid. The convention for unused levels matters. Extending every check by the identity on invalid inputs could create a product vacuum on unused computational labels.

Allow any unitary circuit \(U\) of depth at most \(d\) with gates of diameter at most \(R\), measured in the line graph of the lattice. Each qubit is located at its edge. There are no ancillary wires, measurements or discards in \(U\). The gates and encodings may vary arbitrarily from site to site. Take \(d,R\) integral, set \(L=dR\) and fix \(b=L+12\). In both time directions a support expands by at most \(L\) edge steps. Indeed each layer enlarges it only by the supports of gates that meet it, and reversing the circuit preserves the diameter bound.

Write \(S_r(w)\) for a square grid of maximum-coordinate radius \(r\) centered at a vertex \(w\), with all edges having both endpoints in the square, all their qubits and all contained faces. Write \(S_r\) when the center is clear. We require \(m\ge\alpha n\) disjoint embedded regular grid patches \(S_{150b}(w_i)\) for a fixed \(\alpha>0\), with ordinary grid stars at every interior vertex. We take their centers more than \(400b\) vertex steps apart. These conditions apply, for example, to sufficiently fine square subdivisions of the cube surface. On each face place centers on a grid of spacing \(401b\) in the middle half of the face. This gives a positive density for fixed \(b\) and keeps the relevant light cones inside the grids.

\begin{main}[Low-energy bands]\label{thm:main}
Assume \eqref{eq:T}. For the fixed data above there exists \(\kappa_*>0\). Fix \(\epsilon\ge0\), \(\tau>0\) and an integer \(M\ge0\), with \(\epsilon+\tau<\kappa_*\). Let \(W=H+V\), where \(V\) is Hermitian, satisfies \(\lambda_{\max}(V)-\lambda_{\min}(V)\le\epsilon n\), and is a sum of terms each meeting at most \(M\) checks of \(H\). Write
\[
 E_0(W)=\min\operatorname{spec} W,\qquad
 Q=\one_{(-\infty,E_0(W)+\tau n]}(W).
\]
There is \(c>0\) such that for all sufficiently large \(n\), uniformly in these perturbations, the encodings, the circuits and the vectors \(v\),
\begin{equation}\label{eq:main}
 \norm{Q U^\dagger v}^2\le 2^{-cn}\chi(v)\norm v^2 .
\end{equation}
In particular, every unit \(x\in\ran Q\) obeys
\begin{equation}\label{eq:approx}
 \chi_\delta(Ux)\ge (1-\delta^2)\,2^{cn}\qquad(0\le\delta<1).
\end{equation}
\end{main}

The bare result takes \(V=0\). A term meets a check if their specified supports share an edge. No commutation or individual strength bound on the perturbing terms is needed. In particular, no gap is required for \(W\). The rate \(c\) can depend on \(M,\epsilon,\tau\) in addition to the data determining \(\kappa_*\). The depth and range are fixed before the choice of energy density.

To pass from \eqref{eq:main} to \eqref{eq:approx}, the distance from \(Ux\) to the line of any admissible approximant \(v\ne0\) is at most \(\delta\). Thus \(1-\delta^2\le|\langle Ux,v\rangle|^2/\norm v^2\le\norm{Q U^\dagger v}^2/\norm v^2\). For a unit vector \(x\) with only a mean-energy bound \(\langle x,(W-E_0(W)I)x\rangle\le e n\), the spectral theorem gives \(\norm{(I-Q)x}\le\sqrt{e/\tau}\), so the triangle inequality replaces \(1-\delta^2\) in \eqref{eq:approx} by \((\sqrt{1-\delta^2}-\sqrt{e/\tau})_+^2\), where \(t_+=\max(t,0)\).

\subsection{What the rank bound adds}
Zhang, Kim, Bao and Vijay \cite[Theorems~1--3 and~5]{ZKBV} relate non-Abelian fusion multiplicities to extensive long-range magic in string-net models. Their local obstruction excludes normalized stabilizer projectors on sufficiently large balls after shallow circuits. They localize a purification in a buffer and factorize separated balls \cite[proofs of Lemma~2 and Theorem~3]{ZKBV}. Their Eq.~(69) uses clean disks and an eigenstate count to estimate a coherent low-energy component against one stabilizer. We use the same physical mechanism. We give a finite-group proof in physical qubits, then use the resulting mixed marginals to control an entire stabilizer span.

To see the scale of the distinction, suppose a band projector \(P\) obeys \(\norm{Ps}^2\le 2^{-an}\) for all unit stabilizers \(s\). Minimizing the squared coefficient sum \((\sum_i|c_i|)^2\) over \(v=\sum_i c_i s_i\) gives the stabilizer extent. For unit \(v\) with \(\chi(v)=r\), Sinha and Lovitz \cite[Theorem~1.1]{SL} therefore give
\[
 \norm{Pv}^2\le 2^{-an+O(\sqrt{r\log(r+1)})}.
\]
This already excludes ranks up to a small multiple of \(n^2/\log n\) at constant overlap wherever the individual estimate holds. Theorem~\ref{thm:main} excludes ranks up to a positive exponential rate.

There is also a general individual-vector band theorem. For finite-range translation-invariant lattice interactions, \cite[Theorem~4(1)]{Dictionary} gives exponential suppression at every rank rate below a variational minimum \(I(e)\), with lower bands obtained by negating the interaction. A separate maximum controls the size of a common list for the whole band. A positive minimum would suffice there for a bound of the form \eqref{eq:main}, by using a smaller rate and the trivial bound for larger ranks. We obtain a positive exponent without evaluating \(I(e)\). Our bound is uniform even over spatially varying rotations that break translation invariance.

The proof starts with the reduction from mixed disks to pure factors in Section~\ref{sec:shell}. Section~\ref{sec:local} obtains the disk obstruction using four electric charges on a reference sphere. Section~\ref{sec:clean} applies both steps to every choice of clean patches and bounds the bare band by a positive exponential moment. Section~\ref{sec:transfer} compares spectral subspaces, allowing also exponentially decaying couplings across bare energies. Section~\ref{sec:gibbs} gives the mixed-state consequence.

\section{Bell measurements on separating shells}\label{sec:shell}

A stabilizer code is the common \(+1\) space of a commuting group \(\mathcal G\) of signed Hermitian qubit Paulis excluding \(-I\). Write \(\sproj(A)\) for the normalized code projectors on \(A\), including \(I/2^{|A|}\), with \(|A|\) here counting qubits. The normalized projector has the expansion
\begin{equation}\label{eq:stab}
 \pi=2^{-|A|}\sum_{g\in\mathcal G}g .
\end{equation}
Indeed the group average projects onto the code and only the identity has nonzero trace. Partial trace to a subset retains precisely the Paulis supported there, with the new dimensional prefactor. These facts hold in particular for one-dimensional codes, the pure stabilizers.

We write \(\rho_D(x)\) for the marginal of a unit vector \(x\) on registers \(D\), omitting \(x\) when clear. The trace norm \(\norm\cdot_1\) has no factor \(1/2\). Distinguish the distance to \(\sproj(A)\) from the distance to the convex hull of pure stabilizers. The bit with probabilities \(3/4,1/4\) in the computational basis belongs to that convex hull but has positive distance to \(\sproj(A)\).

\begin{main}[Separating shells]\label{thm:shell}
Assume \eqref{eq:T}. Fix a bound on the numbers of qubits in each \(A_i,B_i\) and a constant \(\eta>0\). Suppose \(A_i\cup B_i\), \(1\le i\le\ell\), are disjoint, with \(A_i\cap B_i=\varnothing\), and put \(C_i=(A_i\cup B_i)^c\). Let \(x\) be a unit vector such that
\begin{equation}\label{eq:decouple}
 \rho_{A_i C_i}=\rho_{A_i}\otimes\rho_{C_i},\qquad
 \rho_{\cup_i B_i}=\bigotimes_i\rho_{B_i},\qquad
 \min_{\pi\in\sproj(A_i)}\norm{\rho_{A_i}-\pi}_1\ge\eta .
\end{equation}
Then for constants \(K\ge1\), \(0<\sigma<1\) uniform under these bounds and every vector \(v\),
\begin{equation}\label{eq:shell}
 |\langle x,v\rangle|^2\le K\,\chi(v)\sigma^\ell\norm v^2 .
\end{equation}
\end{main}

The two product identities do different jobs. The first isolates a pure factor on each success. The second controls the total probability of few successes. Neither is required of \(v\).

\subsection{The pure-product estimate}
For a pure unit vector \(z_i\) write \(h(z_i)=1-\max_s|\langle s,z_i\rangle|^2\), maximizing over unit stabilizers. For any fixed block size bound and \(h_*>0\), there are \(K\ge1\), \(0<q<1\) such that for a product \(z=\bigotimes_{i=1}^j z_i\) of blocks with \(h(z_i)\ge h_*\),
\begin{equation}\label{eq:pure}
 |\langle z,w\rangle|^2\le K^2 q^j \chi(w)\norm w^2 .
\end{equation}
Indeed, the all-error part of Gamboa Salazar \cite[Theorem~2 and \S6.1]{GS} under \eqref{eq:T} gives \(\chi_\delta(z)\ge (1-\delta^2)2^{c' j}\) for every \(0\le\delta<1\) at large \(j\). Its finite cover of the compact set of separated blocks bounds the group size and guarantees a fixed positive fraction of usable blocks. Thus both the exponent and the onset can be taken uniform over the factors. If \(\langle z,w\rangle\ne0\), take \(\delta\) to be the distance to the line of \(w\) and use the best multiple of \(w\). This gives \eqref{eq:pure} with \(q=2^{-c'}\), enlarging \(K\) for short products, including the empty product.

\subsection{Extracting factors while retaining all records}
For a matrix \(D\) put \(\vect(D)=\sum_{a,b}D_{ab}\ket a\ket b\). Conjugate-copy Bell measurements occur in stabilizer entropy estimation \cite[Algorithm~2]{HLK}, and conjugate evolution followed by a partial EPR projection occurs in the decoder of Yoshida and Kitaev \cite[\S4]{YK}. Hou et al.\ \cite[Eq.~(3)]{Hou} form a reflected copy by vectorizing a reduced density operator in topological codes. See also Akella \cite[pp.~2--3]{Akella} for the distinction between vectorizing \(\rho\) and \(\sqrt\rho\) in the study of nonlocal magic. The bra for the identity Bell outcome is invariant under \(V\otimes\bar V\) for every unitary \(V\) on a shell. Thus the contraction needs no choice of basis adapted to the purification. We keep the interiors of all successful shells.

\begin{figure}[t]
 \centering
 % The successful branch and one three-shell record, with arbitrary shell outcomes.
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,text=ink,>=Latex,
 wire/.style={line width=.65pt,draw=ink!70},
 reg/.style={minimum width=1.12cm,minimum height=.60cm,inner sep=2pt,line width=.65pt},
 inside/.style={reg,fill=pool,draw=lake},
 shell/.style={reg,fill=sand,draw=ember},
 outside/.style={reg,fill=mist,draw=ink!70}]
 \node[font=\small\bfseries] at (3.8,1.80) {A successful contraction};
 \node[font=\small\bfseries] at (12.05,1.80) {One pattern of successes};
 \draw[ink!30] (8.5,-1.40)--(8.5,2.00);
 \node at (0,.96) {\(x\)};
 \node at (0,-.96) {\(\bar x\)};
 \foreach \y in {.96,-.96}{
   \draw[wire] (1.14,\y)--(3.98,\y);
 }
 \draw[wire,draw=ember] (2.56,-.96)--(2.56,.96);
 \node[inside] at (1.14,.96) {\(A\)};
 \node[inside] at (1.14,-.96) {\(\bar A\)};
 \node[shell] at (2.56,.96) {\(B\)};
 \node[shell] at (2.56,-.96) {\(\bar B\)};
 \node[outside] at (3.98,.96) {\(C\)};
 \node[outside] at (3.98,-.96) {\(\bar C\)};
 \node[fill=white,inner sep=3pt,text=ember] at (2.56,0) {\(\bra{\Phi_B}\)};
 \draw[wire,->] (4.5,0)--(5.57,0);
 \node[inside,minimum width=2.3cm] at (6.92,.78) {\(\vect(\rho_A)\)};
 \node at (6.92,0) {\(\otimes\)};
 \node[outside,minimum width=2.3cm] at (6.92,-.78) {\(\vect(\rho_C)\)};
 \foreach \i/\y in {1/.98,2/.0,3/-.98}{
   \node at (9.24,\y) {\(B_{\i}\)};
   \draw[wire,->] (11.92,\y)--(12.64,\y);
 }
 \foreach \i/\y in {1/.98,3/-.98}{
   \node[inside,minimum width=2.03cm] at (10.80,\y) {identity};
   \node[anchor=west,inner sep=1pt] at (12.85,\y) {keep \(z_{\i}\)};
 }
 \node[shell,minimum width=2.03cm] at (10.80,0) {other};
 \node[anchor=west,inner sep=1pt] at (12.85,0) {measure disk};
\end{tikzpicture}
 \caption{The identity Bell outcome on \(B,\bar B\) isolates the doubled interior. The output is shown up to a scalar. In the illustrated three-shell record, the second outcome fails. Resolving every unused wire leaves the two indicated factors. The norm estimate sums over all records, including those with no successes.}
 \label{fig:shell}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:shell}]
Work with \(X=x\otimes\bar x\), conjugating in the physical computational basis. This is an algebraic comparison of vectors and requires no physical conjugation procedure. Measure corresponding qubits of each shell and its copy in the Bell basis. For \(d_i=\dim\mathcal H_{B_i}\), declare success when the resulting bra is
\(\bra{\Phi_{B_i}}=d_i^{-1/2}\sum_b\bra b\bra b\), the identity Bell outcome on every pair. If we measure this shell first, the output, ordered by paired registers, is
\begin{equation}\label{eq:vector}
 d_i^{-1/2}\vect(\rho_{A_i C_i})=
 d_i^{-1/2}\vect(\rho_{A_i})\otimes\vect(\rho_{C_i}).
\end{equation}
In fact the entry at \((a,c),(a',c')\) before rescaling is
\(\sum_b x_{abc}\overline{x_{a'bc'}}\).
The success probability is
\begin{equation}\label{eq:success}
 p_i=\frac{\tr(\rho_{A_i C_i}^2)}{d_i}
     =\frac{\tr(\rho_{B_i}^2)}{d_i}\ge d_i^{-2}\ge p_*>0 ,
\end{equation}
by purity of \(x\) and the size bound. The second identity in \eqref{eq:decouple} on both copies gives joint independence of the shell outcomes on \(X\).

On each record, keep the disk pairs of successful shells and measure every other unmeasured qubit in the computational basis (Figure~\ref{fig:shell}). For any of the successes we can put its shell measurement first, since the shell measurements are disjoint. All subsequent operations on that record act away from its disk pair. Hence a nonzero output on \(X\) is proportional to the tensor product over the successes of the pure factors
\begin{equation}\label{eq:zi}
 z_i=\frac{\vect(\rho_{A_i})}{\norm{\rho_{A_i}}_{\HS}},
 \qquad \norm{\rho}_{\HS}^2=\tr(\rho^\dagger\rho).
\end{equation}
The first marginal of \(z_i\) is \(\rho_{A_i}^2/\tr(\rho_{A_i}^2)\). Were \(z_i\) a stabilizer, \eqref{eq:stab} would put this marginal in \(\sproj(A_i)\). Taking the positive square root and normalizing its trace gives the same normalized projector, contradicting \eqref{eq:decouple}. Compare the purification and Choi-state criteria in \cite[Theorem~3 and Lemma~2]{VLH}. At each allowed size the set of densities satisfying the distance bound is compact, the map in \eqref{eq:zi} continuous and the set of stabilizer rays finite. Thus a common \(h_*>0\) works in \eqref{eq:pure}.

Let \(K_h\) be the linear map of a complete record \(h\), with \(j(h)\) successes. Resolving all outcomes gives \(\sum_h K_h^\dagger K_h=I\), even though the output spaces differ. Each \(K_h\) takes a stabilizer to zero or a stabilizer ray. Indeed a Bell basis change is Clifford, and computational slicing is Pauli postselection followed by removal of the measured bit. For a pure stabilizer, a Pauli measurement either has a fixed outcome or replaces one anticommuting generator with the signed measured Pauli after making the other generators commute with it. The measured bit then factors, and \eqref{eq:stab} gives a pure stabilizer on the remaining bits.

It suffices to take \(v\) unit. Since conjugation preserves stabilizers, \(Y=v\otimes\bar v\) has rank at most \(\chi(v)^2\), as does \(K_hY\). For identical independent trials, Gamboa Salazar \cite[Lemma~9]{GS} sums over the number of exact outputs. Here the shell probabilities and the pure factors can differ, and the input can be entangled across patches. By \eqref{eq:pure} and Cauchy--Schwarz,
\begin{align}
 |\langle x,v\rangle|^2
 &=|\langle X,Y\rangle|
 \le K\chi(v)\sum_h q^{j(h)/2}\norm{K_h X}\norm{K_h Y}\notag\\
 &\le K\chi(v)\bigg(\sum_h q^{j(h)}\norm{K_hX}^2\bigg)^{1/2}
 =K\chi(v)\prod_i(1-p_i+p_iq)^{1/2}.\label{eq:branches}
\end{align}
The last equality averages \(q^{j(h)}\) over the shell outcomes on \(X\), since the final computational measurements sum to one conditionally. On \(Y\) we used only the rank bound and completeness. Thus \eqref{eq:shell} holds with \(\sigma=\sqrt{1-p_*(1-q)}\).
\end{proof}

A single postselection can hide the difficulty with fixed error. If the joint disk marginal is a product, contracting the entire complement of dimension \(D\) against a single identity Bell bra gives the desired product of vectorizations, with probability \(\tr(\rho_{\cup_i A_i}^2)/D\). This is positive but can be exponentially small. A fixed error before contraction can overwhelm the output. Conversely, local success probabilities alone give insufficient control of \eqref{eq:branches}. Take pure nonstabilizer disks in product and one-qubit shells jointly in \((\ket{0^\ell}+\ket{1^\ell})/\sqrt2\). Each disk still factors from its exterior. On two copies the computational strings disagree everywhere with probability \(1/2\), as detected by the \(Z\otimes Z\) parities of the Bell outcomes. On that event no shell succeeds. We will establish the joint product law separately.

\section{A qubit in a punctured grid}\label{sec:local}
We now prove the distance bound in \eqref{eq:decouple}. Kitaev \cite[Eqs.~(15)--(16)]{Kitaev} describes the protected multiplicity space left after the local charge data are fixed. The obstruction in \cite[Theorems~1--2 and Eq.~(26)]{ZKBV} compares noncommuting states in such a space with the commutativity forced by a stabilizer projector. Our argument uses a reference qubit and requires a unique ground state only on an auxiliary sphere. We recover a logical qubit from a punctured region even though its states agree with the vacuum on the support of each check meeting that region.

\subsection{Geometry and the reference vacuum}
Take a sufficiently large square refinement of a cube with a patch \(S_{150b}\) in a face interior, suppressing the central vertex in the notation. Let \(\psi\) be the vacuum on this sphere. On any closed surface assign \(g_w\in G\) to each vertex in \(\vtx\) and label the edge \(u\to v\) by \(x_{uv}(g)=g_u g_v^{-1}\). These labels are flat. They determine \(g\) up to a simultaneous right translation, since \(x_{uv}(g)=x_{uv}(g')\) implies \(g_u^{-1}g'_u=g_v^{-1}g'_v\). The vertex actions are transitive on the labelings of this form. Hence
\begin{equation}\label{eq:gauge}
 \psi=|G|^{-(|\vtx|-1)/2}\sum_{[g]}\ket{x(g)}
\end{equation}
is a unit ground vector, using the encoded basis and summing over right-translation orbits. On the sphere any flat labeling has this form by path independence, since face relations contract every loop. Gauge invariance forces constant amplitudes on this single orbit of labelings, so \(H\ge I-\ket\psi\bra\psi\) there by commutation and integrality of energy. See also \cite[Theorem~2.4]{Cui}.

Figure~\ref{fig:patch} shows the regions defined by
\begin{align}
 A&=S_{110b},\qquad B=S_{140b}\setminus A,\qquad
 v_a=(\pm 50b,\pm 50b),\quad 1\le a\le 4,\notag\\
 \Omega&=S_{100b}\setminus\bigcup_a S_{15b}(v_a),\qquad
 F=(S_{95b})^c\cup\bigcup_a S_{18b}(v_a).\label{eq:regions}
\end{align}
The four marks use all sign choices. Set operations here refer to edges. A dressed check is \(UCU^\dagger\) for a bare satisfaction check \(C\). Use as its support the forward light cone of the original check, taking all qubits of each edge reached. Let \(J\) bound the number of dressed checks whose supports meet \(\Omega\), counting checks even when their supports coincide. The underlying bare check has an edge within \(L\) steps of \(\Omega\), so its center vertex or entire face lies in \(S_{102b}\). We may take \(J=(204b+1)^2+(204b)^2\), counting vertices and faces.

\begin{figure}[t]
 \centering
 % Boundaries are to scale within each panel, with different zoom factors.
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,text=ink,
 boundary/.style={draw=ink,line width=.65pt},
 guide/.style={draw=ink!75,line width=.5pt},
 extent/.style={draw=ember,dash pattern=on 2.4pt off 1.7pt,line width=.65pt}]
 \node[font=\small\bfseries] at (0,2.91) {Clean patch and shell};
 \node[font=\small\bfseries] at (8.6,2.91) {Punctured region and enlarged holes};
 \begin{scope}[x=.016cm,y=.016cm]
  \draw[boundary,fill=white] (-150,-150) rectangle (150,150);
  \draw[draw=ember,fill=sand,line width=.65pt] (-140,-140) rectangle (140,140);
  \draw[draw=lake,fill=pool,line width=.65pt] (-110,-110) rectangle (110,110);
  \node at (0,9) {\(A\)};
  \node[font=\footnotesize] at (0,-14) {retained disk};
  \node[text=ember] at (0,125) {\(B\)};
  \draw[guide] (150,125)--(176,125) node[right] {\(150\)};
  \draw[guide] (140,56)--(176,56) node[right] {\(140\)};
  \draw[guide] (110,-13)--(176,-13) node[right] {\(110\)};
  \node[text=ember,font=\footnotesize] at (0,-125) {Bell measurement};
 \end{scope}
 \begin{scope}[shift={(8.6,0)},x=.024cm,y=.024cm]
  \draw[draw=lake,line width=.75pt,fill=pool] (-100,-100) rectangle (100,100);
  \draw[extent] (-95,-95) rectangle (95,95);
  \foreach \u/\v/\i in {-50/50/1,50/50/2,-50/-50/3,50/-50/4}{
   \draw[draw=lake,line width=.65pt,fill=white] (\u-15,\v-15) rectangle (\u+15,\v+15);
   \draw[extent] (\u-18,\v-18) rectangle (\u+18,\v+18);
   \fill[ink] (\u,\v) circle[radius=1.8pt];
   \node[anchor=south,font=\footnotesize] at (\u,\v+18) {\(v_{\i}\)};
  }
  \node at (0,0) {\(\Omega\)};
  \draw[guide] (100,82)--(117,82) node[right] {\(100\)};
  \draw[guide] (95,50)--(117,50) node[right] {\(95\)};
  \draw[guide] (68,-43)--(85,-23)--(117,-23) node[right] {\(18\)};
  \draw[guide] (65,-58)--(85,-71)--(117,-71) node[right] {\(15\)};
 \end{scope}
\end{tikzpicture}
 \caption{Two uses of the same square patch, with radii in units of \(b\). Left, the disk \(A\) and its measured shell \(B\) sit inside the clean square. Right, the four marks are removed from \(\Omega\). The dashed boundaries show how \(F\) enlarges the holes and the exterior to cover the backward light cone of \(\Omega^c\). Its complement still has connected corridors.}
 \label{fig:patch}
\end{figure}

\begin{proposition}\label{prop:margin}
On the reference sphere every allowed encoding and circuit obeys
\[
 \min_{\pi\in\sproj(A)}\norm{\rho_A(U\psi)-\pi}_1\ge\frac1{2J}.
\]
\end{proposition}

\subsection{Fixed rows and two invariant tensors}
Choose an irreducible unitary representation \(R_0\) of \(G\) of dimension \(s>1\). Otherwise the regular representation would be a sum of characters, contradicting faithfulness for a non-Abelian group. At the four marks take \(R_a\) in the order \(R_0,\bar R_0,R_0,\bar R_0\). In their tensor space consider
\[
 t_{\parallel}=\frac1s\sum_{i,j=1}^s\ket{i,\bar i,j,\bar j},
 \qquad
 t_{\times}=\frac1s\sum_{i,j=1}^s\ket{i,\bar j,j,\bar i}.
\]
Both are invariant under the simultaneous action of \(G\), since a representation paired with its conjugate fixes the identity tensor. Their unit norms and inner product \(1/s<1\) give a two-dimensional span.

Choose an orthonormal basis \(t_0,t_1\) of this logical qubit. Fix unit rows \(r_a\) on the representation spaces. For \(t\) in this span put
\begin{equation}\label{eq:charges}
 f_t(g)=s^2\Big(\bigotimes_{a=1}^4 r_a R_a(g_{v_a})\Big)t,\qquad
 \ket{\Psi_t}=|G|^{-(|\vtx|-1)/2}\sum_{[g]} f_t(g)\ket{x(g)} .
\end{equation}
Right invariance makes the sum well defined. The uniform average of \(R_a(g)^\dagger r_a^\dagger r_a R_a(g)\) commutes with the irreducible action and has trace one, so it is \(I/s\). Independence at the four marks gives
\(\E_g\overline{f_u(g)} f_t(g)=\langle u,t\rangle\), with all vertex variables independently uniform. This proves that \(t\mapsto\Psi_t\) is an isometry. The unmarked stars fix \(\Psi_t\) because the amplitudes ignore those vertex variables. Flatness gives every face check. At a mark, averaging the nontrivial irreducible representation gives zero, so its star projector annihilates \(\Psi_t\).

We need agreement with the vacuum on small regions away from the charges, and simultaneous erasure of the exterior and all four holes. For any set \(D\) of edges with nonempty complement connected on its incident vertices \(W_D\), an arbitrary operator \(O_D\) on \(D\) has matrix element
\begin{equation}\label{eq:aligned}
 \bra{\Psi_u}O_D\ket{\Psi_t}=
 \E_g\sum_{g'_{\vtx\setminus W_D}}
 \overline{f_u(g)} f_t(g')\,
 \bra{x_D(g)}O_D\ket{x_D(g')},\qquad g'_{W_D}=g_{W_D}.
\end{equation}
Indeed the labels off \(D\) must agree. Their equality determines a common right translation on \(W_D\). Aligning it to the identity selects exactly one primed representative per contributing orbit. Averaging over the unprimed assignments repeats each orbit equally, accounting for the normalization. The remaining primed variables are summed.

If \(D\) is a small square in the face interior containing no marked vertex, all marked variables are shared, independent of the kernel involving \(O_D\). Their average gives \(\langle u,t\rangle\) times the vacuum matrix element. The complement is connected on its incident vertices, since the surrounding grid joins every boundary vertex to the exterior.

Take next \(D=F\) in \eqref{eq:regions}. The removed squares are disjoint and strictly inside \(S_{95b}\). The grid outside their vertex boxes is connected by the horizontal and vertical corridors between and around the boxes, and every incident hole boundary vertex has an edge to this grid. Thus \eqref{eq:aligned} applies. Regard its right side as a sesquilinear form on the \emph{full} \(s^4\)-dimensional tensor space by the row formula for \(f_t\). Independently for each hole \(a\), right multiply both assignments at all vertices incident to that hole by \(h_a\in G\). The four vertex sets are disjoint from one another and from the exterior component of \(F\). This operation permutes the aligned summation domain and fixes both \(F\)-labelings. Off \(F\), labels may change together. The effect on the form is conjugation by \(\bigotimes_a R_a(h_a)\). Averaging one factor at a time replaces its matrix by a scalar identity on that factor, by irreducibility. Hence the full form is scalar, and
\begin{equation}\label{eq:scalar}
 \bra{\Psi_u}O_F\ket{\Psi_t}=\lambda(O_F)\langle u,t\rangle .
\end{equation}
Only the aligned form was extended to all tensors. The independent actions need not preserve the invariant span on which the orbit kets are defined.

\subsection{Dressing and recovery}
The past cone of \(\Omega^c\) lies in \(F\). Indeed, in \(L\) edge steps the exterior of \(S_{100b}\) cannot reach \(S_{95b}\) and the holes of radius \(15b\) expand within radius \(18b\). Each dressed check support meeting \(\Omega\) lies in \(A\) and has edge diameter at most \(2+2L\). Its pullback through \(U\) adds at most \(L\) steps. Thus a square of radius \(4b\) about an endpoint of the meeting edge contains the entire pullback, allowing an extra step for the other endpoint. For each mark at least one endpoint of this edge is outside its radius-\(15b\) square, so either endpoint is at distance at least \(15b\) from the mark. The small square misses all the marks.

It follows that the dressed logical vectors \(u_i=U\Psi_{t_i}\) agree with the dressed vacuum \(u=U\psi\) on each such check support, by \eqref{eq:aligned}. By \eqref{eq:scalar} their outside reductions on \(\Omega^c\) coincide and their outside cross reduction vanishes. In an eigenbasis of this common outside density on its positive spectrum, write
\[
 u_i=\sum_a\sqrt{\lambda_a}\ket{i,a}_{\Omega}\ket a_{\Omega^c}.
\]
The diagonal and cross identities give \(\langle j,b\mid i,a\rangle=\delta_{ij}\delta_{ab}\) for the inside vectors. There is therefore a channel acting on \(\Omega\) alone recovering the logical qubit. On their span map \(\ket{i,a}\) to \(\ket i\ket a\) and discard the second index. On the orthogonal complement assign any fixed output, first measuring which subspace contains the input. Applied to
\[
 \Lambda=\frac{\ket0_{\rm ref}\,u_0+\ket1_{\rm ref}\,u_1}{\sqrt2}
\]
this recovers an exact Bell pair with the reference.

\subsection{From recovery to a trace-norm margin}
\begin{proof}[Proof of Proposition~\ref{prop:margin}]
Suppose \(e=\norm{\rho_A(u)-\pi}_1<1/(2J)\) for a normalized stabilizer projector \(\pi\). For each dressed check support \(S\) meeting \(\Omega\), let \(\pi_S\) be its comparison marginal and \(T_S\) the orthogonal projector onto \(\supp\pi_S\). By \eqref{eq:stab} the signed stabilizers of these marginals, extended by identity, all belong to the group of \(\pi\). They generate a commuting group \(\mathcal G_0\), and \(T=\prod_S T_S\) projects onto its fixed space.

Each marginal of \(\Lambda\) on \(S\) is the vacuum marginal there. A two-outcome test changes by at most half the trace norm between states, so every \(T_S\) succeeds on \(\Lambda\) with probability at least \(1-e/2\). Since the projectors commute,
\begin{equation}\label{eq:union}
 p=\norm{T\Lambda}^2\ge 1-Je/2>3/4.
\end{equation}

Let \(P\) be any Hermitian Pauli on \(\Omega\) commuting with \(\mathcal G_0\). Its restriction to \(S\) commutes with every signed generator of \(\pi_S\), since those generators act trivially off \(S\). Thus it preserves \(\pi_S\). The reductions of \(Pu\) and \(u\) there differ by trace norm at most \(2e\), by the triangle inequality through \(\pi_S\). The corresponding dressed check fails on \(Pu\) with probability at most \(e\). Checks disjoint from \(\Omega\) remain satisfied. The gap on the sphere now gives
\[
 1-|\langle u,Pu\rangle|^2\le \langle Pu,UHU^\dagger Pu\rangle\le Je<1/2.
\]
Consequently all such Paulis on \(\Omega\) commute with one another. For anticommuting Hermitian involutions the sum of squared expectations is at most one, as follows by squaring any real linear combination.

Reduce \(T\Lambda/\sqrt p\) to the reference and \(\Omega\). In its Pauli expansion on \(\Omega\) every coefficient operator on the reference vanishes if the corresponding Pauli anticommutes with any element of \(\mathcal G_0\), by conjugating each test on the reference and \(\Omega\) by that group element on the full system. All remaining Paulis commute by the preceding paragraph. Simultaneous diagonalization on \(\Omega\) makes the state block diagonal with positive reference blocks indexed by an orthonormal basis of \(\Omega\), hence separable.

The recovery channel thus outputs a separable state with the reference. Its Bell probability is at most \(1/2\), by the product-vector bound and convexity. Yet the pullback \(E\) of that Bell test satisfies \(0\le E\le I\) and \(\langle\Lambda,E\Lambda\rangle=1\), so \(E\ge\ket\Lambda\bra\Lambda\). On \(T\Lambda/\sqrt p\) its success probability is at least \(|\langle\Lambda,T\Lambda/\sqrt p\rangle|^2=p\), contradicting \eqref{eq:union}.
\end{proof}

\section{Clean patches and the bare band}\label{sec:clean}
Return to the original surface. On the \(i\)th grid \(S_{150b}(w_i)\) let \(D_i\) be the product of the interior star projectors and all contained face projectors. A vector in its range is \emph{clean} on that patch. No condition is imposed on the rest of the surface.

\begin{lemma}[Clean rectangles]\label{lem:rect}
Let \(S_r\subset S_s\) be concentric squares in a regular patch, \(r<s\). On any unit vector satisfying the interior stars and contained faces of \(S_s\), the \(S_r\) marginal equals the bare reference vacuum marginal with the same orientations and encodings. It factors from the entire exterior of \(S_s\).
\end{lemma}
\begin{proof}
For the unpadded model this uses Cui et al.\ \cite[Theorem~3.1, Eqs.~(25)--(26)]{Cui}. Their theorem fixes the smaller rectangular marginal for every unit vector satisfying the indicated checks on a contractible larger rectangle, when every smaller vertex is interior. To see the transfer with padding, every edge of \(S_s\) lies on a contained face. Hence every register there is valid. Decode those registers. The decoded density is supported on the local constrained subspace, since each check succeeds with probability one. Tensor any unit vector of that subspace with an arbitrary unit vector on the remaining edges of the ordinary reference sphere, matching the patch orientations. The cited theorem fixes its inner marginal to that of the sphere vacuum. Linearity gives the same conclusion for the decoded density, and re-encoding gives the assertion in physical coordinates.

Conditioning on any projection supported off \(S_s\) preserves the constraints. Whenever its probability is positive, the normalized conditioned state has the same inner marginal. Thus the expectation of any inner observable times any exterior projection factors, including in the zero probability case. Exterior projections span the exterior operator space.
\end{proof}

\begin{lemma}\label{lem:allclean}
There are \(K\ge1\), \(0<\sigma<1\) as in Theorem~\ref{thm:shell} such that for every subset \(S\subseteq\{1,\ldots,m\}\),
\begin{equation}\label{eq:subset}
 \norm{D_S U^\dagger v}^2\le K\chi(v)\sigma^{|S|}\norm v^2,
 \qquad D_S=\prod_{i\in S}D_i .
\end{equation}
\end{lemma}
\begin{proof}
Let \(y\) be any unit vector in \(\ran D_S\) and \(x=Uy\). For \(i\in S\) use the sets \(A_i,B_i\) of \eqref{eq:regions}, and put \(C_i=(A_i\cup B_i)^c\). The past of \(A_i\) lies within radius \(112b\), and the past of \(C_i\) misses the square of radius \(120b\). Applying Lemma~\ref{lem:rect} at these radii to the pulled-back observables gives \(\rho_{A_i C_i}(x)=\rho_{A_i}(x)\otimes\rho_{C_i}(x)\). Copy the gates in the past cone of \(A_i\) onto the reference sphere and use identities elsewhere. The copies respect the same gate diameter bound and can be placed at their original depths. Indeed, for \(d\ge1\) even paths of length \(R\le L\) from these gates stay in the regular patch. The same lemma identifies \(\rho_{A_i}(x)\) with the dressed reference marginal, since every pulled-back observable of \(A_i\) has identical expectation there. Proposition~\ref{prop:margin} gives the required common \(\eta\).

For the joint shell condition use the radii \(145b,150b\). The past of \(B_i\) lies in the smaller square, while the past of the union of all other selected shells lies inside their own disjoint patches. The lemma therefore factors \(B_i\) from that entire union. Repeating for the remaining shells proves the second identity in \eqref{eq:decouple}.

The bound in Theorem~\ref{thm:shell} now holds for every such \(y\). Maximizing \(|\langle Uy,v\rangle|^2\) over this whole unit sphere gives precisely the left side of \eqref{eq:subset}, by orthogonal projection. No factor depending on the dimension of the clean space occurs.
\end{proof}

\begin{proposition}[Bare band]\label{prop:bare}
Set \(\kappa_*=\alpha(1-\sigma)\). For fixed \(0\le\kappa<\kappa_*\) there exists \(c_0>0\) such that, for all sufficiently large \(n\),
\begin{equation}\label{eq:bare}
 P_\kappa=\one_{[0,\kappa n]}(H),\qquad
 \norm{P_\kappa U^\dagger v}^2\le 2^{-c_0 n}\chi(v)\norm v^2 .
\end{equation}
\end{proposition}
\begin{proof}
The clean indicators measured on \(u=U^\dagger v\) need not be independent. We use the generalized Chernoff argument of Panconesi and Srinivasan, as in \cite[Theorem~1.1]{IK}, retaining the common prefactor in \eqref{eq:subset}. Let \(v\) be unit and \(N=\sum_{i=1}^m D_i\). Since the projections commute, for \(t>0\)
\[
 \langle u,e^{tN}u\rangle
 =\sum_{S\subseteq\{1,\ldots,m\}}(e^t-1)^{|S|}\norm{D_Su}^2
 \le K\chi(v)(1-\sigma+\sigma e^t)^m.
\]
Each dirty patch costs a failed check distinct from those of the other dirty patches. On the common check basis \(H\ge mI-N\). Thus
\begin{align}
 \norm{P_\kappa u}^2
 &\le K\chi(v)e^{t\kappa n}\big[\sigma+(1-\sigma)e^{-t}\big]^m\notag\\
 &\le K\chi(v)\exp\big(n\{t\kappa+\alpha\log[\sigma+(1-\sigma)e^{-t}]\}\big).\label{eq:mgf}
\end{align}
The expression in braces vanishes at zero with derivative \(\kappa-\kappa_*<0\). Choose a small fixed \(t>0\) and absorb \(K\) by reducing the exponent for large \(n\). Homogeneity gives \eqref{eq:bare}.
\end{proof}

The estimate covers arbitrary coherent superpositions of different excitation patterns. In particular it applies to the order-eight dihedral double with three qubits per edge and any bijective encoding. The pairing Gram matrix in Section~\ref{sec:local} explains why we use a non-Abelian group. For \(s=1\) it is singular. For \(G=(\mathbb Z/2)^3\) in natural binary coordinates the vacuum \eqref{eq:gauge} is uniform on the image of a binary linear map. Translations by that image and phases from its orthogonal complement stabilize it, giving rank one at \(U=I\).

The threshold is only a sufficient one. For example, \(S_r\) contains \(4r(2r+1)\) edges. Our shell has \(k(60000b^2+120b)\) qubits, and the probability floor used in \eqref{eq:success} is \(2^{-2k(60000b^2+120b)}\). Even before the pure-block exponent enters, this makes the guaranteed density extremely small.

\section{Comparison of spectral subspaces}\label{sec:transfer}
A small spectral width alone controls the mean bare energy on the perturbed band. Indeed testing \(W\) on a bare ground vector gives \(E_0(W)\le\lambda_{\max}(V)\), hence
\begin{equation}\label{eq:mean}
 W-E_0(W)I\ge H-\epsilon n I .
\end{equation}
This bounds the mean bare energy by \((\epsilon+\tau)n\) in the window. For \eqref{eq:main} we need exponentially small leakage outside a slightly larger bare band.

\subsection{Bounded bandwidth}
Write \(R_s=\one_{(s,\infty)}(H)\) with \(s\) an absolute energy. A term of \(V\) meeting at most \(M\) checks preserves all joint eigenvalues of the untouched checks. Thus matrix elements between check patterns differing in total violation count by more than \(M\) vanish. We can increase \(M\) to at least one. The strict upper side of the cut gives
\begin{equation}\label{eq:bandwidth}
 R_s V(I-R_{s-M})=0 .
\end{equation}

We use the iteration in Goel \cite[Lemmas~3.1--3.2, in particular Eq.~(3.2)]{Goel}, with the slack chosen below. Recall that if \(A,D\) are Hermitian, \(A\ge uI\), \(D\le vI\), \(u>v\), then the rectangular equation \(AX-XD=Y\) gives
\begin{equation}\label{eq:syl}
 X=\int_0^\infty e^{-tA}Y e^{tD}\,dt,\qquad
 \norm X\le\frac{\norm Y}{u-v}.
\end{equation}
This follows by differentiating \(e^{-tA}Xe^{tD}\) and using the ordered spectral bounds. Here and below an unsubscripted operator norm is the spectral norm.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix \(\epsilon+\tau<\theta<\kappa<\kappa_*\). Subtract the spectral midpoint of \(V\) from \(V\) and \(W\), leaving \(Q\) unchanged. Now \(\norm V\le \epsilon n/2\) and the top of the selected window is at most \((\tau+\epsilon/2)n\). Between \(\ran Q\) and \(\ran R_s\), the operator \(X=R_s|_{\ran Q}\) satisfies
\[
 (H|_{\ran R_s})X-X(W|_{\ran Q})=-R_s V R_{s-M}|_{\ran Q}
\]
by \eqref{eq:bandwidth}. Thus for \(s\ge\theta n\), \eqref{eq:syl} gives
\[
 \norm{R_s Q}\le
 \frac{\epsilon/2}{\theta-\tau-\epsilon/2}\norm{R_{s-M}Q}.
\]
The coefficient is strictly below one. Starting at \(\kappa n\) we have at least \(\lfloor(\kappa-\theta)n/M\rfloor\) iterations, giving \(\norm{R_{\kappa n}Q}\le e^{-c_1 n}\) for some \(c_1>0\) at large \(n\). If \(\epsilon=0\) the tail is zero. By adjunction and Proposition~\ref{prop:bare},
\begin{equation}\label{eq:transfer}
 \norm{Q U^\dagger v}\le
 \norm{P_\kappa U^\dagger v}+\norm{Q R_{\kappa n}}\norm v
 \le \big(2^{-c_0 n/2}\sqrt{\chi(v)}+e^{-c_1 n}\big)\norm v .
\end{equation}
For \(v\ne0\), \(\chi(v)\ge1\). Square and reduce the exponent at large \(n\) to obtain \eqref{eq:main}. The approximation statement follows by the line argument in Section~\ref{sec:intro}.
\end{proof}

The check count supplies the bandwidth for the one-step estimate in \cite[Lemma~3.2]{Goel}. Under a bounded sum of local strengths per site, \cite[Eq.~(6) and proof of Theorem~4]{Dictionary} also compares spectral windows by imaginary-time evolution. Related subspace estimates occur for removing boundary interactions \cite[Theorem~2.3]{AKL}. For eigenstate estimates see \cite[Supplement~S2, Proposition~2]{Yin} and \cite[Theorem~2]{Yu}. Passing from eigenstates to superpositions term by term can introduce a sum of absolute coefficients, as illustrated by \cite[Eq.~(12)]{Yu}. The comparison above acts directly on the spectral projection.

\subsection{Exponential tails in bare energy}
The same transfer \eqref{eq:transfer} applies under the following one-sided comparison. It permits large couplings across nearby energies. The idea is to use the compression of \(W\) on the high side, then shift just that side of the Sylvester equation to exploit orthogonality of adjacent energy slices. For a related use of a high-sector compression in flux truncation see Liang and Qian \cite[Eqs.~(14)--(16)]{LQ}.

\begin{proposition}\label{prop:tails}
Let \(W\) be Hermitian, \(E\) any cutoff and \(Q=\one_{(-\infty,E]}(W)\). Suppose that for fixed \(0<\theta<\kappa\) and constants \(a,B_0,\Delta>0\) independent of \(n\),
\begin{align}
 R_{\theta n}W R_{\theta n}&\ge (E+\Delta n)R_{\theta n},\label{eq:floor}\\
 \norm{R_s W(I-R_{s-\ell})}&\le B_0 n e^{-a\ell}
             \qquad(s\ge\theta n,\ \ell\ge0).\label{eq:tails}
\end{align}
Then \(\norm{R_{\kappa n}Q}\le e^{-c_1 n}\) for some \(c_1>0\) and sufficiently large \(n\). If \(\kappa<\kappa_*\), the conclusions \eqref{eq:main} and \eqref{eq:approx} follow under \eqref{eq:T}.
\end{proposition}
\begin{proof}
Take a step \(h>0\) to be fixed later. Put \(T_j=R_{\theta n+jh}\), \(r_j=\norm{T_jQ}\) for all integers \(j\). For fixed \(j\ge1\) decompose \(I-T_j\) into the orthogonal slices
\[
 S_p=T_{j-p-1}-T_{j-p}\qquad (p=0,1,\ldots).
\]
Only finitely many are nonzero since \(H\ge0\). On the domain \(\mathcal Q=\ran Q\) write \(X=T_j|_\mathcal Q\), \(Y=S_0|_\mathcal Q\), and let
\[
 A=(T_j W T_j/n)|_{\ran T_j},\qquad D=(W/n)|_\mathcal Q,\qquad
 C=(T_j W/n)|_{\ran S_0}.
\]
Since \(W\mathcal Q\subseteq\mathcal Q\),
\[
 AX-XD=-CY+Z,\qquad
 Z=-\sum_{p\ge1}(T_j W S_p/n)|_\mathcal Q .
\]
The spectra of \(A,D\) are separated in order by at least \(\Delta\), by \eqref{eq:floor} and \(T_j\le R_{\theta n}\). Each \(S_p\) lies below or at the cut \(s-ph\), where \(s=\theta n+jh\), and \(S_p\le T_{j-p-1}\). Applying \eqref{eq:tails} at \(\ell=ph\) therefore gives \(\norm C\le B_0\) and \(\norm Z\le B_0\sum_{p\ge1}e^{-aph}r_{j-p-1}\).

For \(g\ge0\) add \(gX\) on both sides and use \eqref{eq:syl} for \(A+gI,D\). The column with entries \(X,Y\) has norm \(r_{j-1}\), since \(T_j+S_0=T_{j-1}\) is an orthogonal sum. The row \([gI,-C]\) has norm at most \(\sqrt{g^2+B_0^2}\). Consequently
\[
 (\Delta+g)r_j\le \sqrt{g^2+B_0^2}\,r_{j-1}+\norm Z .
\]
Choosing \(g=B_0^2/\Delta\) gives
\begin{equation}\label{eq:rec}
 r_j\le \frac{B_0}{\sqrt{B_0^2+\Delta^2}}\,r_{j-1}
      +\frac{B_0\Delta}{B_0^2+\Delta^2}
          \sum_{p\ge1}e^{-aph}r_{j-p-1}.
\end{equation}
The first coefficient is less than one for every \(B_0/\Delta\). Take \(h\) large enough that the sum of all coefficients is less than one. By geometric convergence this remains true after multiplying the first coefficient by \(e^\mu\) and each summand coefficient by \(e^{\mu(p+1)}\), for some sufficiently small \(\mu>0\). Starting with \(r_j\le1\le e^{-\mu j}\) for \(j\le0\), induction gives \(r_j\le e^{-\mu j}\) for every positive \(j\). Take \(j=\lfloor(\kappa-\theta)n/h\rfloor\) and use \(R_{\kappa n}\le T_j\). This proves the comparison, and \eqref{eq:transfer} applies as claimed.
\end{proof}

For example, keep \(\epsilon+\tau<\theta<\kappa<\kappa_*\) and the small spectral width of \(V\). By \eqref{eq:mean} the compression bound \eqref{eq:floor} holds for \(E=E_0(W)+\tau n\) with \(\Delta=\theta-\epsilon-\tau\). Instead of a uniform check count, suppose \(V=\sum_l V_l\) with \(V_l\) touching \(M_l\) checks and
\[
 \sum_l e^{a M_l}\norm{V_l}\le B_0 n .
\]
Only terms with \(M_l>\ell\) can contribute across a cut of width \(\ell\), proving \eqref{eq:tails}. One can further add a positive operator \(F_+\) annihilating a bare ground vector, with its own such weighted sum bound. The ground test on this vector and the lower bound on the high compression persist, increasing only the coupling constant. Examples are sums of \((I-A_v)K_v(I-A_v)\) with \(0\le K_v\le C'I\) of bounded support and bounded multiplicity per vertex. No smallness of the fixed \(C'\) is needed.

The direction of the comparison matters. No upper spectral bound on \(W\) enters Proposition~\ref{prop:tails}. Conversely a small width without control of energy jumps need not give small leakage. For \(H=n\operatorname{diag}(0,1)\) and \(V=n\zeta\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\) the probability of the upper bare level in the perturbed ground state is \((1-1/\sqrt{1+4\zeta^2})/2\) by diagonalization. This is a fixed positive number for any fixed \(\zeta>0\). This example tests the spectral comparison alone.

\section{A test for low-temperature mixtures}\label{sec:gibbs}
Energy and heat can witness magic through the stabilizer gap and bounds on heat exchange \cite[\S\S V--VI]{Heat}. Equilibrium magic can also refer to pure states in a thermal ensemble, as in \cite[p.~5]{Sarma}. We ask how close the Gibbs density operator itself can come to a mixture of short stabilizer superpositions after shallow rotations.

Let \(\mathcal C_r\) be the convex hull of states \(U^\dagger\ket v\bra v U\) with \(\norm v=1\), \(\chi(v)\le r\), for \(r\ge1\) and allowed circuits. Each component may use a different circuit and a different span. This class also includes the reductions of rank-at-most-\(r\) pure states on system and auxiliary qubits followed by an allowed system rotation. Resolving the auxiliary qubits in the computational basis expresses each reduction as a mixture of normalized slices of rank at most \(r\).

\begin{samepage}
\begin{corollary}\label{cor:gibbs}
Suppose \eqref{eq:main} holds for the band ending at \(E_0(W)+\tau n\). For \(\rho_\beta=e^{-\beta W}/\tr(e^{-\beta W})\) with \(\beta\tau>k\log 2\),
\[
 \inf_{\omega\in\mathcal C_r}\frac12\norm{\rho_\beta-\omega}_1
 \ge 1-e^{-(\beta\tau-k\log 2)n}-r2^{-cn}.
\]
For every exact signed decomposition \(\rho_\beta=\sum_j a_j\omega_j\) with \(\omega_j\in\mathcal C_r\),
\[
 \sum_j|a_j|\ge \frac{2^{cn}}{r}\,\tr(Q\rho_\beta).
\]
\end{corollary}
\end{samepage}
\begin{proof}
Equation~\eqref{eq:main} and linearity give \(\tr(Q\omega)\le r2^{-cn}\) throughout \(\mathcal C_r\). Keeping just a ground contribution to the partition function bounds \(\tr((I-Q)\rho_\beta)\) by \(2^{kn}e^{-\beta\tau n}\). Test the two states with \(Q\) for the first inequality and apply the same functional to the signed sum for the second.
\end{proof}

This use of a spectral test is related to the robustness witness in \cite[Eqs.~(70)--(73)]{ZKBV}. Already an individual stabilizer bound would give a test against mixtures of single stabilizers. Combining it with the extent estimate from Section~\ref{sec:intro} would extend this to \(r=o(n^2/\log n)\) under the same individual bound. For fixed \(\beta,\tau\) with \(\beta\tau>k\log 2\), the single global test \(Q\) gives trace distance tending exponentially to one even for \(r=2^{o(n)}\).

The signed bound is on total absolute weight. The argument gives no lower bound on the number of signed terms alone, no local measurement protocol and no thermal memory lifetime. The sufficient inverse temperature depends on circuit depth through the choice of \(\tau\). The proof leaves open a depth-independent threshold, as well as the behavior of more general simulation representations.

\section*{Contributions}
Mark Gladden directed the research and takes responsibility for the manuscript. AI tools contributed to the mathematical derivations, criticism of the arguments, literature review, finite checks and preparation of the text and figures. The results are justified by written proofs, with the rank estimates conditional on \eqref{eq:T}.

\small
\setlength{\bibsep}{5pt}
\raggedright
\bibliographystyle{plainnat}
\bibliography{references}
\end{document}